\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headsep=7mm]{geometry}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype,booktabs}
\usepackage{xcolor}
\definecolor{ink}{HTML}{124D67}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A Lean 4 formalization of Sobolev growth and kinetic energy escape for the cubic NLS on the square torus},
  pdfauthor={Xi Chen},pdfsubject={Research announcement}}
\input{glyphtounicode}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Hs}[2][s]{\lVert #2\rVert_{H^{#1}}}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\repo}{https://github.com/xiericchenpku-sudo/Bourgain-conjecture-Lean}
\newcommand{\rev}{4162e7f45f29b4676189c9370429ed7cba790d8c}
\newcommand{\filelink}[2]{\href{\repo/blob/\rev/#1}{\code{#2}}}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\title[Sobolev growth and kinetic energy escape in Lean 4]{A Lean 4 formalization of Sobolev growth and kinetic
  energy escape for the defocusing cubic NLS on the square torus}
\author{Xi Chen}
\thanks{Department of Mathematics and Computer Science, University of Basel.
  Email \href{mailto:xi01.chen@unibas.ch}{\texttt{xi01.chen@unibas.ch}}.}
\date{}

\newcommand{\Aw}{\mathcal A^1}
\newcommand{\An}[1]{\lVert #1\rVert_{\Aw}}
\newcommand{\Kn}{\mathcal K}
\newcommand{\stmt}[3]{\par\medskip\noindent
  \textbf{Theorem~#1 of \cite{#2}} \textit{(#3).}\enspace\ignorespaces}
\newcommand{\parthead}[2]{\par\smallskip\noindent\textup{(#1)} \textit{#2.}\enspace\ignorespaces}
\begin{document}
\begin{abstract}
We announce Lean~4 proofs of six theorems on the defocusing cubic
Schr\"odinger equation on the square torus. At a prescribed order
$s>1$, the Sobolev norm can tend to infinity arbitrarily slowly.
We also construct smooth solutions for which all higher Sobolev
norms tend to infinity. One such solution has a precompact forward
orbit in $H^1$. For each $0<\gamma<1$ we construct another for which
more than a fraction $\gamma$ of the energy escapes to high frequencies
and $\Hs{u(t)}=t^{s-1+o(1)}$ for every $s>1$.
\end{abstract}
\maketitle

\section{Divergence at a prescribed Sobolev order}
Bourgain asked how fast the higher Sobolev norms of a solution
of periodic defocusing cubic nonlinear Schr\"odinger equations can grow \cite[pp.~43--44]{B}.
We give the full statements of the results formalized in Lean from
\cite{C1,C2,C3}, retaining the theorem numbers of the three papers.
Throughout we consider
\begin{equation}\label{eq:nls}
  i\partial_t u+\Delta u=|u|^2u,\qquad
  (t,z)\in\R\times\T^2,\quad z=(x,y),\quad \T=\R/(2\pi\Z).
\end{equation}
Here $u$ is complex valued and $\Delta=\partial_x^2+\partial_y^2$.
With $d\mu=dx\,dy/(2\pi)^2$ and $|k|$ the Euclidean length, we use
\[
 \widehat f(k)=\int_{\T^2} f(z)e^{-ik\cdot z}\,d\mu(z),\qquad
 \Hs{f}^2=\sum_{k\in\Z^2}(1+|k|^2)^s|\widehat f(k)|^2 .
\]
Write $\widehat u(t,k)=\widehat{u(t)}(k)$. All Sobolev orders are real.
All time asymptotics are as $t\to+\infty$.
A global $H^s$ solution with datum $f$ belongs to $C(\R,H^s(\T^2))$
and satisfies, in $H^s$ for every $t\in\R$,
\begin{equation}\label{eq:duh}
 u(t)=e^{it\Delta}f-i\int_0^t e^{i(t-r)\Delta}
                   \bigl(|u(r)|^2u(r)\bigr)\,dr .
\end{equation}

\stmt{1.1}{C1}{Small initial data}
For every $s>1$ and every $\varepsilon>0$ there exist
$f\in H^s(\T^2)$ with $\Hs{f}<\varepsilon$ and a global $H^s$ solution
$u$ of \eqref{eq:nls} with $u(0)=f$ such that
\[
                 \lim_{t\to+\infty}\Hs{u(t)}=+\infty .
\]

\stmt{1.2}{C1}{Arbitrarily slow divergence}
Fix $s>1$. Let $G\colon[0,\infty)\to(0,\infty)$ be nondecreasing
with $G(t)\to\infty$. For every $\varepsilon>0$ one can choose $f,u$
as in Theorem~1.1 of \cite{C1} and a strictly increasing sequence of
positive integers $K_j\to\infty$, indexed by $j\ge1$, such that
\[
 \sup_{t\ge0}\left|\Hs{u(t)}^2-\#\{j\ge1:K_j^s\le t\}\right|<\infty,
 \qquad \Hs{u(t)}=o(G(t)).
\]
There are real times $\tau_j$ such that for every $j\ge1$,
\[
 (1+K_j^2)^{s/2}\bigl|\widehat u(t,(K_j,0))\bigr|\ge\tfrac12
                       \qquad(t\ge\tau_j).
\]
One may also prescribe a nondecreasing function
$\ell\colon[1,\infty)\to(0,\infty)$ with $\ell(r)\to\infty$ as
$r\to\infty$. For every $\varepsilon>0$, one can then choose
$f,u,(K_j),(\tau_j)$ satisfying all the preceding conclusions and
$\tau_j\le K_j^s\ell(K_j)$ for every $j\ge1$.

\newpage
\section{Simultaneous growth for smooth data}\label{sec:smooth}
A smooth solution is a function $u\in C^\infty(\R\times\T^2)$
satisfying \eqref{eq:nls} pointwise. We call a function \emph{axial}
if it is independent of $y$. Write $\Aw$ for the weighted Wiener
space with norm
\[
                  \An{f}=\sum_{k\in\Z^2}(1+|k|)|\widehat f(k)|.
\]
By an axial solution we mean an axial function $a\in C(\R,\Aw)$
satisfying \eqref{eq:duh} in $\Aw$ with $f=a(0)$. In this class the
integral equation is equivalent to the system
\begin{equation}\label{eq:mode}
 i\frac{d}{dt}\widehat a(t,k)=|k|^2\widehat a(t,k)
       +\widehat{|a(t)|^2a(t)}(k)\qquad(k\in\Z^2,\ t\in\R).
\end{equation}
In particular, $a$ is jointly continuous in $(t,x,y)$.
Almost periodicity in $\Aw$ means that $a(t)$ is the uniform limit
on $\R$, in the $\Aw$ norm, of finite sums
$\sum_{j=1}^m e^{i\omega_j t}f_j$ with $\omega_j\in\R$ and $f_j\in\Aw$.

\stmt{1.1}{C2}{Simultaneous divergence}
There is a smooth solution $u$ such that
\begin{equation}\label{eq:div}
          \lim_{t\to+\infty}\Hs{u(t)}=+\infty
                             \qquad\text{for every }s>1 .
\end{equation}
Moreover, there is a $\delta>0$ such that for every smooth axial
$f$ with $\An{f}<\delta$, every integer $N\ge0$ and every
$\varepsilon>0$, one can find such a solution satisfying
\begin{equation}\label{eq:near}
  \max_{|\beta|\le N}\|\partial_z^\beta(u(0)-f)\|_{L^\infty(\T^2)}
        <\varepsilon .
\end{equation}
Thus the initial datum can be taken in any $C^\infty$ neighborhood of $f$.

\stmt{1.2}{C2}{Asymptotic motion and growth rates}
There is a smooth solution $u$ satisfying \eqref{eq:div} and
both \textup{(i)} and \textup{(ii)} below. Moreover, there is a
$\delta>0$ such that for every smooth axial $f$ with $\An{f}<\delta$,
every integer $N\ge0$ and every $\varepsilon>0$, one can choose
such a solution satisfying \eqref{eq:near}.

\parthead{i}{The limiting orbit}
There is an axial solution $a$ of \eqref{eq:nls}, almost periodic
in $\Aw$, such that
\[
 \lim_{t\to+\infty}\An{u(t)-a(t)}=0,\qquad
 \overline{\{a(t):t\in\R\}}^{\,\Aw}
               \cap\bigcup_{s>1}H^s(\T^2)=\varnothing .
\]

\parthead{ii}{Growth on long intervals}
There is a sequence $b_q>1$, $q=1,2,\ldots$, with $b_q\to\infty$
such that for every $s>1$,
\begin{equation}\label{eq:window}
 \Hs{u(t)}=o(t^{s-1}),\qquad
 \lim_{q\to\infty}\sup_{1\le\alpha\le q}
 \left|\frac{\log\Hs{u(b_q^\alpha)}}{\log b_q}-(s-1)\right|=0 .
\end{equation}
The supremum is over real $\alpha$. Writing
$g_s(t)=\log\Hs{u(t)}/\log t$ for $t>1$, we have
\[
 \liminf_{t\to+\infty}g_s(t)=0,\qquad
 \limsup_{t\to+\infty}g_s(t)=s-1 \qquad(s>1).
\]

\stmt{1.3}{C2}{An upper bound for all smooth solutions}
For every smooth solution $u$ of \eqref{eq:nls} and every $s>1$
there is a constant $C_{u,s}>0$ such that
\[
       \Hs{u(t)}\le C_{u,s}(1+|t|)^{s-1}\qquad(t\in\R).
\]
If $\{u(t):t\ge0\}$ has compact closure in $H^1(\T^2)$, then
$\Hs{u(t)}=o(t^{s-1})$ as $t\to+\infty$.

\lead{Sharpness}
The forward orbit in Theorem~1.2 of \cite{C2} is precompact in $H^1$.
Indeed, $a$ has relatively compact range in $\Aw$ by almost periodicity,
and $u(t)-a(t)\to0$ in $\Aw\hookrightarrow H^1$. Continuity gives
compactness on bounded closed time intervals.
In \eqref{eq:window} the denominator is $\log b_q$ throughout
the interval. Taking $\alpha=1$ and $\alpha=q$ gives
$g_s(b_q)\to s-1$ and $g_s(b_q^q)\to0$. Thus no smaller exponent works in Theorem~1.3, even on this orbit.

\newpage
\section{Escape of kinetic energy}
For the next theorem we use the mass and energy
\[
 M(f)=\int_{\T^2}|f|^2\,d\mu,\qquad
 E(f)=\int_{\T^2}\bigl(|\nabla f|^2+\tfrac12|f|^4\bigr)\,d\mu .
\]
For $S\subseteq\Z^2$ and $L\in\R$, define
\[
 \Kn_S(f)=\sum_{k\in S}|k|^2|\widehat f(k)|^2,\qquad
 \Kn_{\ge L}(f)=\Kn_{\{k\in\Z^2:\,|k|\ge L\}}(f).
\]

\stmt{1}{C3}{Escape of kinetic energy}
Given $\eta>0$ and $0<\gamma<1$, there is a smooth solution $u$
of \eqref{eq:nls} with $\Hs[1]{u(0)}<\eta$ for which the following
three assertions hold simultaneously.

\parthead{i}{High frequencies}
There is a number $K>\gamma E(u(0))>0$ such that
\begin{equation}\label{eq:tail}
 \lim_{L\to\infty}\liminf_{t\to+\infty}\Kn_{\ge L}(u(t))
 =\lim_{L\to\infty}\sup_{t\ge0}\Kn_{\ge L}(u(t))=K .
\end{equation}
More precisely, set $R_n=2^{n/2}$ for integers $n\ge0$.
There are constants $0<c<C$ and a sequence of real times $(T_n)_{n\ge0}$
with $T_n<T_{n+1}$ for all sufficiently large $n$ and
\[
 \frac{T_{n+1}}{T_n}\longrightarrow\sqrt2,\qquad
 \frac{T_n}{R_n}\longrightarrow\infty,\qquad
 \frac{\log T_n}{\log R_n}\longrightarrow1 .
\]
For $S_n=\{k\in\Z^2:cR_n\le |k|\le CR_n\}$, one has
\begin{equation}\label{eq:ann}
    \lim_{n\to\infty}\ \sup_{T_n\le t<T_{n+1}}
                \bigl|\Kn_{S_n}(u(t))-K\bigr|=0 .
\end{equation}

\parthead{ii}{The axial solution}
There exists an axial solution $v$ of \eqref{eq:nls}, almost periodic
in $\Aw$ in the sense of Section~\ref{sec:smooth}, such that for every $t\in\R$,
\[
        M(v(t))=M(u(t)),\qquad E(v(t))=E(u(t))-K .
\]
For every $0\le\sigma<1$,
\[
                 \lim_{t\to+\infty}\Hs[\sigma]{u(t)-v(t)}=0 .
\]

\parthead{iii}{Growth at every higher order}
For every $s>1$ there are constants $A_s,B_s>0$ such that for all
sufficiently large $n$ and every $t\in[T_n,T_{n+1})$,
\[
             A_s R_n^{s-1}\le\Hs{u(t)}\le B_s R_n^{s-1}.
\]
The constants may depend on $s$ and on the solution. The same
$u,v,K,c,C$ and $(T_n)$ work for every $s>1$. For each such $s$,
\begin{equation}\label{eq:sharp}
 \lim_{t\to+\infty}\frac{\log\Hs{u(t)}}{\log t}=s-1,\qquad
 \Hs{u(t)}=o(t^{s-1}).
\end{equation}

\lead{Consequences for the growth rate}
Put $R(t)=R_n$ on $[T_n,T_{n+1})$ for large $n$. Since
$T_{n+1}/T_n\to\sqrt2$, we have $\log t=\log T_n+O(1)$ there.
Thus $R(t)=t^{1+o(1)}$, whereas $R(t)/t\le R_n/T_n\to0$.
Together with the two-sided estimate in \textup{(iii)}, these
relations give \eqref{eq:sharp}. In particular,
\[
       \lim_{t\to+\infty}t^{-\varepsilon}\Hs{u(t)}=+\infty
                   \qquad(0<\varepsilon<s-1).
\]
Hence Bourgain's proposed bound $\Hs{u(t)}=O_{u,s,\varepsilon}(t^\varepsilon)$
for every $\varepsilon>0$ fails on the square torus \cite[pp.~43--44]{B}.

\lead{Two different orbits}
For the solution in Theorem~1.2 of \cite{C2}, the Fourier projections
onto $|k|<L$ converge to the identity uniformly on the compact
$H^1$ closure of the forward orbit. Hence
$\sup_{t\ge0}\Kn_{\ge L}(u(t))\to0$ as $L\to\infty$.
For the solution in Theorem~1 of \cite{C3}, this limit is
$K=E(u(0))-E(v(0))>0$ by \eqref{eq:tail} and \textup{(ii)}.

\newpage
\section{The formal statements in Lean}
\lead{A prescribed order}
In the two theorems of \cite{C1}, $s$ is fixed before choosing the
datum. The file
\filelink{2611.24906v4-Theorems-1.1-1.2-Lean/EquivalenceAudit.lean}{EquivalenceAudit.lean}
relates \eqref{eq:duh} on the quotient torus to the formulations
using periodic representatives and Fourier coefficients. In particular,
the integral in \eqref{eq:duh} is a Bochner integral in $H^s$.
In Theorem~1.2 of \cite{C1}, the lower bound on each mode
$(K_j,0)$ gives a contribution of at least $1/4$ to the squared
norm for all $t\ge\tau_j$.

\lead{One solution for every order}
For \cite{C2}, the definition in \code{Cascades.lean} expressing
\eqref{eq:div} reads
\begin{quote}\small\ttfamily
def Divergence (U : $\R$ $\to$ Plane) : Prop :=\\
\hspace*{1em}ClassicalSolution U $\wedge$\\
\hspace*{1em}$\forall$ s : $\R$, 1 < s $\to$ Tendsto (fun t => Hnorm s (U t)) atTop atTop
\end{quote}
In \code{Growth}, the sequence $(b_q)$ in \eqref{eq:window} is also
chosen before $s$. The proof of Theorem~1.2 of \cite{C2} uses
\code{Spatial.smooth\_cascades} from
\filelink{2612.00529v2-Lean/Cascades/MainResults.lean}{MainResults.lean}.
Its conclusion includes \code{RatesConclusion}, defined in
\filelink{2612.00529v2-Lean/Cascades/SlabCompare.lean}{SlabCompare.lean},
which also records compactness of the forward orbit closure in
$\Aw$ and $H^1$.

For the axial solution, the code expresses the Duhamel identity
coefficient by coefficient for arbitrary initial times. This yields the identity in $\Aw$
since $\Aw$ is a Banach algebra, the free group is strongly continuous
there and the Fourier coefficients separate points. The code uses
the weight $(1+|k|^2)^{1/2}$ for the Wiener topology of the orbit
closure. This gives the same topology as $\Aw$, since
$(1+|k|^2)^{1/2}\le 1+|k|\le\sqrt{2}\,(1+|k|^2)^{1/2}$.

\lead{The energy defect}
For \cite{C3}, the file
\filelink{2612.07792v1-Lean/Theorem1/Target.lean}{Target.lean}
imports only Mathlib modules and states the theorem for periodic
functions, with the equation for $v$ written as in \eqref{eq:mode}.
The file
\filelink{2612.07792v1-Lean/Theorem1/ExactStatement.lean}{ExactStatement.lean}
compares this formulation with the one on the quotient torus
using the $\Aw$ integral equation. The comparison keeps $u,v,K,c,C$
and the entire sequence $(T_n)$ fixed. In \code{Theorem1.lean},
\code{EnergyEscape.as\_transcribed} uses \code{EnergyEscape.theorem\_one}
directly as a proof of \code{StatementCheck.Target}.

\lead{Source files}
The \href{https://sites.google.com/view/xi-chens-webpage/lean-project}{project page}
links to the papers and the
\href{\repo/tree/\rev}{source repository}. The table lists the entry files for
commit \code{4162e7f45f29}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.03}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Theorem & Entry file & Lean declaration\\
\midrule
\cite{C1}, Thm.~1.1 &
\filelink{2611.24906v4-Theorems-1.1-1.2-Lean/PaperStatements.lean}{PaperStatements.lean} &
\code{PaperV4.Theorem\_1\_1}\\
\cite{C1}, Thm.~1.2 & & \code{PaperV4.Theorem\_1\_2}\\[2pt]
\cite{C2}, Thm.~1.1 &
\filelink{2612.00529v2-Lean/Cascades.lean}{Cascades.lean} &
\code{Cascades.Paper.theorem\_1\_1}\\
\cite{C2}, Thm.~1.2 & & \code{Cascades.Paper.theorem\_1\_2}\\
\cite{C2}, Thm.~1.3 & & \code{Cascades.Paper.theorem\_1\_3}\\[2pt]
\cite{C3}, Thm.~1 &
\filelink{2612.07792v1-Lean/Theorem1.lean}{Theorem1.lean} &
\code{EnergyEscape.theorem\_one}\\
\bottomrule
\end{tabular*}
\end{center}
Run \code{lake build} in each of the three project directories.
All use Lean~4.34.1 and Mathlib at revision \code{d13f23b723b8}.
After importing the entry module, one can inspect the logical
dependencies of a theorem with \code{\#print axioms} followed by its name.

\medskip
\noindent\textit{Acknowledgment.} I used OpenAI Codex in preparing this announcement.


\begin{thebibliography}{4}
\setlength{\itemsep}{2pt}
\bibitem{B} J.~Bourgain, \href{https://doi.org/10.1007/978-3-0346-0422-2_2}{\emph{Problems in Hamiltonian PDE's}},
Geom. Funct. Anal., Special Volume, Part~I (2000), 32--56.
\bibitem{C1} X.~Chen, \emph{Infinite cascades for the defocusing cubic nonlinear Schr\"odinger equation on the square torus},
\href{https://arxiv.org/abs/2611.24906v4}{arXiv:2611.24906v4}.
\bibitem{C2} X.~Chen, \emph{Smooth solutions with unbounded Sobolev norms for the defocusing cubic nonlinear Schr\"odinger equation on the square torus},
\href{https://hexagonmath.org/2612.00529v2}{Hexagon 2612.00529v2}.
\bibitem{C3} X.~Chen, \emph{Escape of kinetic energy for the defocusing cubic Schr\"odinger equation on the square torus},
\href{https://hexagonmath.org/2612.07792v1}{Hexagon 2612.07792v1}.
\end{thebibliography}
\end{document}